\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Diophantine equations with one algebraic coordinate},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Diophantine equations with one algebraic coordinate}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 26 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a computable totally real field in which
a fixed cubic in three or four variables has an undecidable
set of target values.
All but one coordinate are ordinary integers, and every
affirmative input has a quadratic witness.
The proof assigns a prime to each candidate quadratic field
and uses its valuation to exclude unintended products.
A different quartic construction works up to full rings
of integers after composition with any given totally real
number field.
Every parameter in the quartic progression has dense rational
points integral at any prescribed finite set of primes.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying few-variable equations and their
extensions and supplied earlier manuscripts. OpenAI's Codex
agents developed the mathematical arguments, wrote the text
and ran finite checks. The deductions here have not undergone
external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Can one keep the number of variables small while changing
the domain of just one variable? We begin with the two
polynomials
\[
         Y(Y+26xy+23),\qquad Y(Y+26xy+26z^2+23).
\]
Ask whether one of them can take a given value \(2q\),
with \(q\) prime, \(x,y,z\) ordinary integers and \(Y\)
an algebraic integer in a fixed computable field. We give
one field where either problem is computably enumerable
complete. On the chosen prime inputs no ordinary integer
solution exists. Restricting \(Y\) back to \(\Z\) thus
destroys the reduction.

Davis, Putnam, Robinson and Matiyasevich \cite{DPR,Mat}
showed that Diophantine equations represent all computably
enumerable sets. The preprint of Sun and Xie \cite[Theorem~1.1]{SX}
uses four natural numbers or five integers, and gives a
representation with three integers and one nonnegative
integer. The distinction between the domains is essential.
Our results concern extensions of the integers. They leave
open the questions with three or four arbitrary integers.
Poonen \cite{Poonen03} and Poonen and Shlapentokh
\cite{PS35} developed undecidability constructions using
large subrings. Here our first two fields are unions of
quadratic composita. Local splitting is used in different
ways in these two constructions. For context on finite
local degrees and the Northcott property see Checcoli
and Fehm \cite{CF143}.

\paragraph{One field for mixed domains.}
In \eqref{eq:mixed143}, \(a=2q,\ S=\sum x_j^2\),
\(U=x_1x_2+\sum_{j\ge3}x_j^2\). The two displayed
cubics are \(T_{q,2}\) and \(T_{q,3}\) with the target
moved to the right. The companion \(B\) replaces \(U\)
by a single integer. In \(C\) the coefficient of \(Y\)
in the expanded polynomial is \(2(a+S)+1\), and \(P\)
is its translate obtained by adding \(a+S\) to the root.
The first coordinates are integers for \(B,T,C\) and
rationals for \(P\). Effective Northcott means that one
can list the elements up to any rational height bound.

\begin{restated}{th:mixed143}
There is a computable strictly increasing sequence of primes
\(q_i\), independent of the set to be represented, with the
following property. For each computably enumerable set \(W\)
of positive integers there is a computable totally real
multiquadratic field \(M_W\) with
\[
 i\in W\quad\Longleftrightarrow\quad
     \text{the indicated equation at }q_i\text{ has a solution}.
\]
This holds for each row of \eqref{eq:mixed143}, simultaneously
for all \(k\), with \(Y\in\mathcal O_{M_W}\). For any number
field \(F\) it still holds for \(i>|\operatorname{disc}F|\)
when the allowed set of \(Y\)'s is enlarged up to \(FM_W\)
in the first three rows, or up to \(\mathcal O_{FM_W}\) in
the last. For such an \(i\in W\), all the solutions in all
these problems generate the same quadratic field over \(\Q\)
through their \(Y\)-coordinate. For \(F=\Q\) there is no
restriction on \(i\).

The hypersurfaces are smooth and geometrically integral,
with all variables essential. They have nonsingular integral
points over every \(\Z_l\) and real points. For every finite
set of primes one can use the same ordinary integer base
coordinates at all of them, with the \(Y\)-derivative a unit.
There is no point with all coordinates ordinary integers.
For \(B,T\) only the constant term varies. On these varieties
rational points simultaneously integral at any prescribed finite
set of primes are Zariski dense.

All \(M_W\) lie in one computable totally real multiquadratic
field. Each completion of this ambient field at a rational
prime has degree at most four, attained at a computable finite
stage in the sense that subsequent steps do not enlarge it.
Ramification is tame. The composita with \(F\), for the ambient
field and for \(M_W\), have effective Northcott and decidable
rings of integers, uniformly in \(F\) and the enumerator.
\end{restated}

For an elementary illustration let \(q=53\) and \(U=0\).
The discriminant is \(23^2+8\cdot53=953\). It lies
between \(30^2\) and \(31^2\), and the algebraic integer
\((\sqrt{953}-23)/2\) attains the target 106. A field
containing this root represents the target. To prevent a
different \(U\) from giving a solution when a row is
absent, the construction must control the entire set of
quadratic fields in a compositum. Figure~\ref{fig:main143}
shows the role of the prime selected for each entry.
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=large,row sep=large]
 i\in W\arrow[r,"{\text{select }(i,n)}"]&
 \sqrt{d_{i,n}}\in M_W\arrow[d,"\text{quadratic formula}"]\\
 \text{row } i\text{ present}\arrow[u,"\text{selection rule}"]&
 \text{solution at }q_i\arrow[l,"\text{valuations}"']
\end{tikzcd}
\caption{Each selected square root has a prime of odd
valuation in its radicand. The discriminants in every other
row avoid that prime, whatever the integer base coordinates.}
\label{fig:main143}
\end{figure}

\paragraph{A field for full rings.}
In the next result \(A_3=X^2-dY^2-p\),
\(A_4=X^2-dY^2-p(1+2W)^2\), and
\(F_j=A_j^2+Z(Z+1)\). The coordinate order is \(X,Y,Z,W\)
with \(W\) absent in the three-variable case. A computable field
always comes with a membership algorithm in a fixed
effective algebraic closure of \(\Q\).

\begin{restated}{th:allrings143}
There is an infinite totally real multiquadratic field \(M\)
with effective Northcott and decidable membership, with the
following properties. Fix an effective numbering of computably
enumerable subsets \(D_a\) of \(\mathbb N\).
\begin{enumerate}
\item There is a computable map \((a,i)\mapsto p\) to primes
\(p>11\), \(p\equiv61\bmod120\), such that for \(d=2\),
\(j=3,4\), and \emph{every} set of tuples
\[
     \mathcal O_M\times\Z^{j-1}\ \subseteq\ \mathcal D
                              \ \subseteq\ \mathcal O_M^j ,
\]
\[
           i\in D_a\quad\Longleftrightarrow\quad
       F_j=0\text{ has a solution in }\mathcal D .
\]
In fact the first lower factor can be reduced to the algebraic
numbers \(\sqrt b\in M\) with \(b\) a positive nonsquare integer,
using only the positive root.
\item Given any totally real number field \(E\), one can instead
compute a single prime \(d=d(E)>100\), a residue
\(\lambda\bmod d\) and then primes \(p\equiv1\bmod120\),
\(p\equiv\lambda\bmod d\), with
\(p=p(E,a,i)\) so that the same
equivalence holds with upper bound \(\mathcal O_{EM}^j\).
The lower bound and the field \(M\) are unchanged. In
particular one may take the full ring of integers of \(EM\).
\item In the first family take any integer \(p\equiv61\bmod120\).
In the second take any integer in the indicated pair of
residue classes. Even without primality, the quartics are
smooth and geometrically
integral over \(\Q\). For every finite set of rational primes
there is a Zariski dense set of rational solutions integral
and smooth modulo all these primes at once.
\end{enumerate}
The positive witnesses have \(X=\sqrt{p+dt^2}\), \(Y=t\),
\(Z=0\) and, when present, \(W=0\) for an integer \(t\).
For \(X^2-dY^2=p\) alone the same equivalences hold,
even with the indicated upper fields in place of their
rings. The simultaneous local assertion concerns the quartics.
The encoding equivalences use the primes from the specified
maps. In particular for \(d=2,\ p=61+120e\) all integer
parameters \(e\) satisfy the geometric and local conclusions,
and the set of soluble parameters is computably enumerable
complete on each indicated computable domain.
\end{restated}

For instance \(p=61,\ d=2,\ Y=2,\ X=\sqrt{69}\)
give \(A_3=69-8-61=0\). Thus a single square root
suffices in this example. For the simultaneous rational
approximation we map an auxiliary Ch\^atelet surface to
the quartic and use the theorem of Colliot-Th\'el\`ene,
Sansuc and Swinnerton-Dyer \cite{CTSSD143,Skor143}.
The full-ring argument instead uses all real conjugates
of \(Z\). They must lie in \([-1,0]\), so integrality
forces \(Z=0\) or \(Z=-1\).

Corollary~\ref{cor:even143} determines the degree spectrum
for the entire progression. Every positive even degree
occurs among totally real fields admitting an integral
point, and no odd degree occurs. In particular the choice
of which quadratic fields enter the fixed infinite field
carries essential information.

Finally, Theorem~\ref{th:cyclicmixed143} replaces quadratic
extensions by cyclic extensions of varying prime degree.
Its equations detect which prime degrees occur in each
subfield of a single procyclic field. The polynomial
degree in this last construction grows with the prime.
The effective results of B\'erczes, Evertse and Gy\H{o}ry
\cite{BEG} give the finite lists once a relevant field
has been specified.

\section[One quadratic coordinate]{One quadratic coordinate and an independent sequence of prime inputs}
\label{sec:mixed143}

Here and below a computable field is given by a membership
algorithm in a fixed effective algebraic closure of \(\Q\).
Effective Northcott means that one can list its elements up
to any given rational bound on absolute multiplicative height.
We use positive indices for programs, rows and columns.

For an odd prime \(q>17\), put \(a=2q\).
Consider the following equations, writing \(S=\sum_{j=1}^k x_j^2\)
for \(k\ge1\). In the row \(T\) take \(k\ge2\) and write
\(U=x_1x_2+\sum_{j=3}^k x_j^2\).
\begin{equation}\label{eq:mixed143}
\begin{array}{lll}
 B_q& Y(Y+26x+23)=a,& x\in\Z,\\
 T_{q,k}&Y(Y+26U+23)=a,&\mathbf x\in\Z^k,\\
 C_{q,k}&Y(Y+2(a+S)+1)=a,&\mathbf x\in\Z^k,\\
 P_{q,k}&Y(Y+1)=(a+S)(a+S+1)+a,&\mathbf x\in\Q^k .
\end{array}
\end{equation}
Only \(Y\) will require an extension. In the last row the same
result holds with \(\Z^k\) or any intermediate domain for the
first coordinates. The degrees are \(2,3,3,4\), respectively,
even counting \(q\) as a variable.

\begin{theorem}\label{th:mixed143}
There is a computable strictly increasing sequence of primes
\(q_i\), independent of the set to be represented, with the
following property. For each computably enumerable set \(W\)
of positive integers there is a computable totally real
multiquadratic field \(M_W\) with
\[
 i\in W\quad\Longleftrightarrow\quad
     \text{the indicated equation at }q_i\text{ has a solution}.
\]
This holds for each row of \eqref{eq:mixed143}, simultaneously
for all \(k\), with \(Y\in\mathcal O_{M_W}\). For any number
field \(F\) it still holds for \(i>|\operatorname{disc}F|\)
when the allowed set of \(Y\)'s is enlarged up to \(FM_W\)
in the first three rows, or up to \(\mathcal O_{FM_W}\) in
the last. For such an \(i\in W\), all the solutions in all
these problems generate the same quadratic field over \(\Q\)
through their \(Y\)-coordinate. For \(F=\Q\) there is no
restriction on \(i\).

The hypersurfaces are smooth and geometrically integral,
with all variables essential. They have nonsingular integral
points over every \(\Z_l\) and real points. For every finite
set of primes one can use the same ordinary integer base
coordinates at all of them, with the \(Y\)-derivative a unit.
There is no point with all coordinates ordinary integers.
For \(B,T\) only the constant term varies. On these varieties
rational points simultaneously integral at any prescribed finite
set of primes are Zariski dense.

All \(M_W\) lie in one computable totally real multiquadratic
field. Each completion of this ambient field at a rational
prime has degree at most four, attained at a computable finite
stage in the sense that subsequent steps do not enlarge it.
Ramification is tame. The composita with \(F\), for the ambient
field and for \(M_W\), have effective Northcott and decidable
rings of integers, uniformly in \(F\) and the enumerator.
\end{theorem}

\subsection{The discriminants and the local choices}
Write
\[
       D_a(X)=(2X+1)^2+4a,\qquad
       f_a(t)=D_a(a+t^2),\qquad H_a=D_a(a).
\]
In the first three rows the quadratic formula gives discriminant
\(D_a(X)\) for \(X=11+13x,\ 11+13U\) or \(a+S\). The last equation is
obtained from the third by adding \(X\) to \(Y\). In this
last row integrality of \(Y\) implies that the rational number
\(X\) is integral, by its monic quadratic equation, hence
\(X\in\Z\). For an integer \(X\ge a\) the discriminant lies
strictly between \((2X+1)^2\) and \((2X+3)^2\). It is odd,
so cannot be square. For the first two rows suppose \(D_a(X)\) were square.
Writing the two roots as integers gives
\(Y(Y+2X+1)=2q\). Factoring \(2q\) shows that
\(2X+1\) is one of \(\pm(2q-1),\pm(q-2)\).
Here \(q\equiv1\bmod13\) by the small prime conditions
below. The four possibilities reduce to \(\pm1\) modulo
13, whereas \(2X+1\equiv23\bmod13\).
Consequently every admissible \(Y\) has degree exactly two.

The first curve is isomorphic to the multiplicative group
over \(\Q\), by solving for \(x\) given \(Y\ne0\). On \(T\) the open set
\(x_1\ne0\) is parametrised by \(Y,x_1\ne0\) and
\(x_3,\ldots,x_k\), by solving for \(x_2\). No component
lies in \(x_1=0\), as the equation does not vanish identically
there. The only critical point of \(U\) is zero, and there
the discriminant is \(23^2+4a>0\), proving smoothness.
In the third row a singularity would require all \(x_j=0\) since
\(Y\ne0\), and then \(H_a=0\), which is impossible. The
restriction \(f_a(t)\) of the discriminant has four distinct
roots in characteristic zero, as \(aH_a\ne0\). Thus the
discriminant cannot be a polynomial square even over an
algebraic closure, and the monic quadratic is geometrically
irreducible. Translation in \(Y\) gives the same conclusions
for the last row. In each row the partial derivatives are
linearly independent over the constants, by comparing the
terms involving \(Y\) and then the independent linear terms
in the base coordinates. Thus no linear change removes a
variable.

Choose the residue of \(a\) at the five small primes as follows.
The bottom row gives a value of \(t\) with \(f_a(t)\) a
nonzero square there. In each column \(-a\) is a nonsquare.
\[
\begin{array}{c|rrrrr}
 l&3&5&7&11&13\\ \hline
 a\bmod l&1&3&1&1&2\\
 t\bmod l&0&0&1&2&3
\end{array}
\]
For \(l\ge17\) not dividing \(aH_a\), the smooth completion
of \(w^2=f_a(t)\) has genus one and two rational points
at infinity. By Hasse's bound \cite[Chapter~V]{AEC},
at least \(l+1-2\sqrt l-2-4>0\) points remain after
discarding infinity and \(w=0\). When \(l\mid H_a\) and
\(l\nmid 2a\), one has \(f_a(t)=4t^2(t^2+2a+1)\)
modulo \(l\), with \(2a+1\ne0\) there. The hyperbola
\(w^2-t^2=2a+1\) has \(l-1\) points, at most four with
\(tw=0\). At \(l\mid a\) use \(t=0\).
For \(l=2\) the discriminant is one modulo eight and the
derivative in \(Y\) is odd.

Consequently one can choose \(t\) divisible by \(a\) and
simultaneously satisfying any finite list of these local
requirements, by the Chinese remainder theorem. Always include 13 and take \(t\equiv3\bmod13\), so that
\(u=(a+t^2-11)/13\) is integral. For \(B,T,C,P\)
use respectively \(x=u\), \((1,u,0,\ldots,0)\), and
\((t,0,\ldots,0)\) for both remaining rows. The common discriminant is \(f_a(t)\)
and the derivative at either root is a square root of this
discriminant up to sign. Hensel lifting gives the assertions
on integral local points. Positivity gives the real points.
For \(B,T\) these local points belong to the indicated
rational charts. Weak approximation in their parameters
therefore gives simultaneous integrality on a Zariski
dense set of rational points, since the integrality
conditions are open at the chosen points.

\subsection{An independent table of quadratic fields}
At stage \(n\ge1\) choose \(q_n\) and then fill the entries
\((i,n)\) for \(1\le i\le n\) in increasing order of \(i\).
Use the following rules, which make no reference to \(W\).
Let \(a_i=2q_i\).

\begin{enumerate}
\item Choose \(q_n>17\) larger than all earlier primes,
discriminants \(H_{a_j}\), and table values. Impose the
five columns above. At every other odd prime \(l\le n\),
every earlier \(q_j\), and every odd prime divisor of
an earlier table value impose
\[
                         \left(\frac{-a_n}{l}\right)=-1 .
\]
The small columns already have this property. The conditions
are compatible by the Chinese remainder theorem and
Dirichlet's theorem. In particular \(D_{a_n}(X)\) never
vanishes modulo any of these odd primes for integer \(X\).

\item For entry \((i,n)\), choose a prime \(r\) larger
than all previous choices, all \(H_{a_j}\) for \(j\le n\),
and all prior table values, such that
\begin{equation}\label{eq:marker143}
 \begin{gathered}
       r>(2n^2)^{(n 2^{n(n+1)/2})^2},\\
       f_{a_i}\text{ splits with distinct roots modulo }r,\qquad
       \left(\frac{-a_j}{r}\right)=-1
                       \quad(j\le n,\ j\ne i).
 \end{gathered}
\end{equation}
To justify this choice let \(N\) be the splitting field of
\(f_{a_i}\). For \(j\ne i\) the prime \(q_j\) does not divide
\(2a_iH_{a_i}\), by size if \(j>i\) and by the nonsquare
condition if \(j<i\). Thus \(N\) is unramified at each such
\(q_j\), as the polynomial has separable reduction and unit
leading coefficient. Valuation at a prime over \(q_j\) now
shows that the classes of \(-a_j\) for \(j\ne i\) are
independent in \(N^\times/N^{\times2}\).
There is an automorphism fixing \(N\) and negating all their
square roots. Chebotarev \cite{LO126} applied to its conjugacy
class proves existence. Direct search finds \(r=r_{i,n}\).

\item Choose \(t_{i,n}\) divisible by \(a_i\), congruent
to three modulo 13, with
\(v_r(f_{a_i}(t_{i,n}))=1\), and such that the positive
integer
\[
                       d_{i,n}=f_{a_i}(t_{i,n})
\]
is a local unit square at all primes through \(n\), at all
primes dividing earlier entries, and at all \(q_j\) for
\(j\le n\). Include two in this list. The valuation follows
by taking any lift of a simple root other than its unique
root lift modulo \(r^2\). The other requirements follow
from the local choices above, with \(t=0\) at \(q_i\).
\end{enumerate}

The prime \(r_{i,n}\) has odd valuation at exactly its own
entry of the entire table. It cannot divide any
\(D_{a_j}(X)\) with \(j\ne i\) and \(X\in\Z\), including
future rows. All table entries are pairwise coprime.
In particular all their square classes are independent.

\subsection{Selection and exclusion of extra solutions}
Adjoin the square roots of the whole table to obtain \(M_*\).
For \(M_W\) retain in row \(i\) only the first column
\(n\ge i\) by which \(i\) has been enumerated, if any.
This selection of entries is decidable by a finite simulation
even when \(W\) is not decidable. The selected \(t_{i,n}\)
gives an integral solution to every row of \eqref{eq:mixed143}
by the common discriminant calculation. Both roots are
algebraic integers by monicity.

Conversely a solution with \(Y\in FM_W\), subject to
integrality in the last row, gives \(\sqrt{D_{a_i}(X)}\in FM_W\)
for some integer \(X\) as above. Put \(D=D_{a_i}(X)\).
Over \(F\) it follows that
\begin{equation}\label{eq:class143}
                   D\prod_{(j,n)\in I}d_{j,n}\in F^{\times2}
\end{equation}
for some finite set \(I\) of selected entries. Indeed it
suffices to work in a finite multiquadratic compositum,
where the quadratic characters are products of the signs
on the generating radicals.

Suppose \(i>|\operatorname{disc}F|\), or \(F=\Q\).
An entry of \(I\) in column \(n\ge i\) must belong to row
\(i\). Otherwise its prime \(r_{j,n}\) is unramified in
\(F\) and has odd valuation on the left of
\eqref{eq:class143}. Each entry in a column \(n<i\)
has prime support avoided by \(D\) and by every later
entry. Both \(D\) and the entries from row \(i\) also
avoid every prime ramified in \(F\), by the choices at
primes through \(i\) and oddness. Taking valuations at
all primes in their support proves
\[
             D\prod_{(i,n)\in I}d_{i,n}\in\Q^{\times2},
\]
using positivity. Since \(D\) is nonsquare, the unique
selected entry in row \(i\) must exist and gives its precise
square class. This proves the claimed equivalence and
uniqueness of the quadratic field.

\paragraph{Local degrees and heights.}
At each odd prime only the first entry divisible by it
can ramify there. Earlier entries generate at most the
unramified quadratic extension, and later entries split.
Thus at most one unramified quadratic and one ramified
quadratic are needed locally. At two every entry splits.
At any fixed prime \(l\), columns from \(l\) on split
completely. This proves the assertions on local degrees
and gives computable stabilisation even for the selected
subfield. To decide ramification at \(l\) it suffices to
check the earlier columns.

Let \(n\ge\max([F:\Q],|\operatorname{disc}F|)\).
At a retained entry of column \(n\) its prime \(r\)
is unramified in the preceding field including \(F\).
The new extension is totally ramified of degree two there.
Write \(d\le n2^{n(n+1)/2}\) for the absolute degree
after the step. For a new element \(\alpha\), if it has
a pole over \(r\) then \(H(\alpha)\ge r^{1/d}\).
Otherwise its difference with its conjugate is nonzero
and vanishes at a prime over \(r\), since inertia acts
trivially on the residue field. Hence
\[
         2H(\alpha)^2\ge H((\alpha-\alpha')^{-1})
                                 \ge r^{1/d}.
\]
In either case \eqref{eq:marker143} gives \(H(\alpha)>n\).
Below any height bound it suffices therefore to search a
computable finite compositum. In a number field of degree
\(b\) all primitive minimal polynomials of elements of
height at most \(B\ge1\) have degree at most \(b\) and
coefficients bounded by \(2^b B^b\), by the Mahler measure
formula. Enumerate and test their roots. Applying this
algorithm with a height bound for one specified number
decides membership. Integrality is tested by the minimal
polynomial. This completes the proof of
Theorem~\ref{th:mixed143}.

\begin{corollary}\label{cor:mixed143}
There is a single computable field \(M\) for which each
solubility problem in \eqref{eq:mixed143} is computably
enumerable complete, even restricted to the increasing
prime list. This includes the fixed polynomials
\[
       Y(Y+26xy+23),\qquad Y(Y+26xy+26z^2+23)
\]
with target value \(2q\). In these two tests the domain
of \(Y\) can be any decidable set between \(\mathcal O_M\)
and a fixed finite extension of \(M\). Each affirmative
instance has infinitely many points.
\end{corollary}
\begin{proof}
Use a complete set with computable padding, for example
the pairs of a halting program and an arbitrary positive
integer in a computable pairing. Any finite extension
is \(FM\) for some number field \(F\). Padding avoids
the finite initial segment in the theorem. The prime
list is decidable by strict increase, and points can be
enumerated. For infinitude on \(T\) with \(k\ge3\) vary
\(x_3\) and compensate in \(x_2\) with \(x_1=1\).
For \(B\) and all \(T\), start from a solution with
\(X=11+13u\) and write \(D_a(X)=d v^2\), \(d>1\)
squarefree. Multiply \(2X+1+v\sqrt d\) by successive
powers of a positive norm-one Pell unit greater than one
congruent to one modulo 26 in \(\Z[\sqrt d]\).
Such a power exists by finiteness of the unit group
modulo 26. The first coefficients stay congruent to 23
modulo 26 and are unbounded. They give infinitely many
new values of \(u\), all realised on \(T\) by \(x_1=1\).
In contrast, on \(C_{q_i,1}\) there are only finitely
many solutions, effectively listable once the entry is
known. In fact \(f_{a_i}(x)=d v^2\) is a separable
quartic equation in ordinary integers and
\cite[Theorem~2.2]{BEG} applies. Without the entry, a
computable bound for the least absolute value of \(x\)
on positive inputs, defined on all inputs, would decide
the complete set by a finite search.
\end{proof}

\begin{corollary}\label{cor:infinite143}
For another single computable subfield of \(M_*\), infinitude
of solutions of \(C_{q_i,1}\) in \(\Z\times\mathcal O_M\)
is \(\Pi^0_2\)-complete.
\end{corollary}
\begin{proof}
Index enumerators by \(i\). In row \(i\) select one entry
for each distinct output, scheduling at most one per column
from column \(i\) onwards, in order of first appearance.
The finite simulation still decides which entries are
selected. Infinitely many give infinitely many distinct
quadratic fields and thus infinitely many points. Finitely
many give only finitely many possible products of their
square classes by \eqref{eq:class143} with \(F=\Q\).
Each product yields only finitely many points by the same
quartic bound. The set of enumerators with infinite output
is \(\Pi^0_2\)-complete. Indeed for a predicate
\(\forall n\,\exists s\,R(i,n,s)\) with computable \(R\),
print the lengths of initial segments for which witnesses
have all been found. Infinitude of the solution set is
itself of this form by enumeration of distinct points.
\end{proof}

\section[Simultaneous local conditions over full rings]{Quartics with a single extended coordinate and rational approximation}
\label{sec:allrings143}

Consider the polynomials
\begin{equation}\label{eq:allrings143}
 \begin{aligned}
 A_3&=X^2-dY^2-p, &
 A_4&=X^2-dY^2-p(1+2W)^2,\\
 F_j&=A_j^2+Z(Z+1) && (j=3,4).
 \end{aligned}
\end{equation}
The order of the variables is \(X,Y,Z\), followed by \(W\)
when present. Only \(X\) needs to range over an extension.
The same coefficient \(d\) will work for all programs and
inputs over each prescribed number field. Here \(M\) is
a new field, independent of the preceding constructions.
\begin{theorem}\label{th:allrings143}
There is an infinite totally real multiquadratic field \(M\)
with effective Northcott and decidable membership, with the
following properties. Fix an effective numbering of computably
enumerable subsets \(D_a\) of \(\mathbb N\).
\begin{enumerate}
\item There is a computable map \((a,i)\mapsto p\) to primes
\(p>11\), \(p\equiv61\bmod120\), such that for \(d=2\),
\(j=3,4\), and \emph{every} set of tuples
\[
     \mathcal O_M\times\Z^{j-1}\ \subseteq\ \mathcal D
                              \ \subseteq\ \mathcal O_M^j ,
\]
\[
           i\in D_a\quad\Longleftrightarrow\quad
       F_j=0\text{ has a solution in }\mathcal D .
\]
In fact the first lower factor can be reduced to the algebraic
numbers \(\sqrt b\in M\) with \(b\) a positive nonsquare integer,
using only the positive root.
\item Given any totally real number field \(E\), one can instead
compute a single prime \(d=d(E)>100\), a residue
\(\lambda\bmod d\) and then primes \(p\equiv1\bmod120\),
\(p\equiv\lambda\bmod d\), with
\(p=p(E,a,i)\) so that the same
equivalence holds with upper bound \(\mathcal O_{EM}^j\).
The lower bound and the field \(M\) are unchanged. In
particular one may take the full ring of integers of \(EM\).
\item In the first family take any integer \(p\equiv61\bmod120\).
In the second take any integer in the indicated pair of
residue classes. Even without primality, the quartics are
smooth and geometrically
integral over \(\Q\). For every finite set of rational primes
there is a Zariski dense set of rational solutions integral
and smooth modulo all these primes at once.
\end{enumerate}
The positive witnesses have \(X=\sqrt{p+dt^2}\), \(Y=t\),
\(Z=0\) and, when present, \(W=0\) for an integer \(t\).
For \(X^2-dY^2=p\) alone the same equivalences hold,
even with the indicated upper fields in place of their
rings. The simultaneous local assertion concerns the quartics.
The encoding equivalences use the primes from the specified
maps. In particular for \(d=2,\ p=61+120e\) all integer
parameters \(e\) satisfy the geometric and local conclusions,
and the set of soluble parameters is computably enumerable
complete on each indicated computable domain.
\end{theorem}

In particular both full rings in the first two parts give
undecidable problems for single equations of total degree
four in three and four unknowns. On the full rings the
solubility sets of parameters are computably enumerable
and many-one complete. The equations are polynomial in
\(p,d\). The maps producing these primes are computable,
with no assertion of polynomial dependence on the index.
The field will be fixed using the universal enumeration.

\begin{proof}
Enumerate all requests of the two types in the theorem in
one computable sequence. A number field of the second type
can be specified by a monic irreducible integer polynomial
with a specified root. We include requests for fields of
all signatures, for use in the corollary below. Let \(N\) be its normal closure.
The label of a request will be its pair \(p,d\). We introduce
one new request per stage, and keep all earlier ones.
Let \(K\) denote the current finite multiquadratic field,
initially \(\Q\). All radicands adjoined to it will be
positive and odd.

For the first type take a fresh prime \(p>11\) congruent to
61 modulo 120 and to one modulo every earlier radicand.
The Chinese remainder conditions agree on the common
factors three and five. The earlier radicands are odd.
We can require it to exceed all earlier primes and radicands.
Dirichlet's theorem and quadratic reciprocity give such a
prime splitting completely in \(K\). Put \(d=2\), so
\((d/p)=-1\), in Legendre notation.
For the second type, on first encountering a field presentation
choose a prime \(d>100\) larger than all previous labels and
radicands and unramified in \(N\). Register this prime for that
presentation permanently. Also fix a nonsquare
\(\lambda\not\equiv\pm1/2\bmod d\) for that presentation. At all subsequent treatments, including
those for other fields, take \(t\) divisible by every registered
prime. All label primes \(p\) are chosen distinct from every
registered prime and larger than all earlier labels. It follows
inductively that \(K\) remains unramified at every registered
prime. Indeed every new radicand is congruent to its own \(p\)
modulo each registered prime.

For each request with this presentation choose a new prime \(p\)
splitting completely in \(KN\Q(\zeta_{120})\) and reducing to \(\lambda\) modulo its registered \(d\).
The compositum is unramified at \(d\). It is therefore disjoint
from \(\Q(\zeta_d)\), which is totally ramified there.
Chebotarev \cite{LO126} gives such primes and direct search
finds one. Now \(p\equiv1\bmod120\), and quadratic reciprocity
gives \((d/p)=-1\). In addition
\[
 \operatorname{disc}_s\big(p(1+s^2)^2+2s(1-s^2)\big)
                     =256(2p-1)^2(2p+1)^2
\]
by taking the resultant with the derivative, so this
discriminant is prime to \(d\).
At stage \(n\) treat each already introduced request whose
enumeration has revealed \(i\in D_a\) by that stage and
which has not yet been treated. At a treatment of label
\(p,d\), adjoin \(\sqrt{b}\) where
\[
                         b=p+dt^2 .
\]
Take \(t\) even and divisible by all registered primes. At every different label \(p',d'\)
already introduced require that \(b\) be a nonzero square
modulo \(p'\). Over \(\mathbb F_{p'}\) the equation
\(v^2-dt^2=p\) has \(p'-1\) or \(p'+1\) solutions by
factorisation or the finite field norm. At most two have
\(v=0\). Thus an allowed residue exists.
To ensure growth, choose a prime \(r>(2n^2)^{(n2^n)^2}\), larger than all
primes and radicands previously used, with
\(r\equiv1\bmod 8pd\). Then \(-p/d\) is a nonzero square
modulo \(r\) by reciprocity. Choose \(t\bmod r^2\) at a
simple root modulo \(r\) and away from its unique lift.
Together the prescriptions give an integer by the Chinese
remainder theorem, with \(v_r(b)=1\). All choices may be
made by deterministic searches.

For completeness, the resulting union \(M\) is infinite
because there are infinitely many positive requests. The
marker \(r\) of each treatment is unramified in the preceding
field, and has valuation one in its new radicand.
At most \(n\) roots have been adjoined by the end of stage
\(n\), since each request is treated only once. For a fixed
number field \(F\) and \(n\ge\max([F:\Q],|\operatorname{disc}F|)\),
the new prime is unramified also in the preceding compositum
with \(F\). The degree after the step is at most \(n2^n\).
As in Theorem~\ref{th:mixed143}, total ramification in the
relative quadratic extension forces every new element to
have height greater than \(n\). This proves effective
Northcott and decidable membership also in \(FM\).
All local degrees of \(M\) are at most four. At odd primes
there are only four square classes locally. At two the odd
radicands are one or five modulo eight.
We do not assert a computable stabilisation stage for this
field at a given prime. Indeed such local information at the
label primes would detect acceptance. A negative label splits completely
whereas a successful treatment adjoins a square root whose
radicand is \(dt^2\bmod p\), or is divisible exactly once
by \(p\) if \(p\mid t\).
\paragraph{Global solutions.}
On a positive request the treatment gives the stated point.
On a negative request the prime \(p\) splits completely in
every finite layer of the indicated upper field. This holds
at introduction by construction, and thereafter every
adjoined radicand is a nonzero square modulo \(p\).
Hence any proposed solution can be embedded into
\(\Q_p\). As \(d\) is a nonsquare unit there, the valuation
of \(X^2-dY^2\) for a nonzero pair is
\(2\min(v_p(X),v_p(Y))\). It cannot equal \(p\) times
a nonzero square.

For an integral solution of the quartic in the totally
real upper field, every conjugate of \(Z\) lies in
\([-1,0]\). If \(Z\ne0\), the absolute norm bound forces
every conjugate to be \(-1\). In either case \(A_j=0\).
Since \(1+2W\ne0\) for an algebraic integer \(W\), the
same valuation argument excludes all negative requests.
This proves the equivalences for arbitrary intermediate
sets, with no closure or effectiveness requirement on them.

\paragraph{Geometry.}
From now on let \(p\) be any integer in the asserted
progressions, possibly negative. It is nonzero and prime
to \(30d\). A singularity would give \(Z=-1/2,\ A_j=\pm1/2\) and
\(\nabla A_j=0\). The critical value of \(A_3\) is \(-p\)
and that of \(A_4\) is zero. Thus both hypersurfaces are
smooth. The discriminant in \(Z\) is
\((1-2A_j)(1+2A_j)\), a product of coprime nonconstant
squarefree polynomials, again by the critical values.
It is not a square even as a rational function over the
algebraic closure, proving geometric integrality.

\paragraph{A surface for rational approximation.}
Put \(P=p\) in the ternary case and
\(P=p(1+2W)^2\) in the quaternary case, fixing any integer
\(W\) with \(W\equiv0\bmod d\) in the latter case.
The following map takes a dense open of a Ch\^atelet
surface to the section \(F_j=0\):
\begin{equation}\label{eq:chatelet143}
 \begin{gathered}
  U^2-dV^2=R_P(s),\qquad R_P(s)=P(1+s^2)^2+2s(1-s^2),\\
 X=\frac U{1+s^2},\qquad Y=\frac V{1+s^2},\qquad
 Z=\frac{-4s^2}{(1+s^2)^2},\qquad
 A_j=\frac{2s(1-s^2)}{(1+s^2)^2}.
 \end{gathered}
\end{equation}
The identity \(A_j^2+Z(Z+1)=0\) is immediate.
The section is geometrically integral by the preceding
argument with \(p\) replaced by \(P\).
Since \(Z\) is nonconstant in \(s\) and \(U,V\) are recovered
from \(X,Y,s\), the map has finite generic fibres and is
dominant.

For every odd integer \(P\), \(R_P\) is irreducible over
\(\Q\). At a root put \(u=s-1/s\). Then \(P(u^2+4)=2u\),
so \(u\) generates an imaginary quadratic field.
If \(u^2+4=2u/P\) were a square \(v^2\) in this field,
we would have \(N(u)=4,\ \operatorname{Tr}(u)=2/P\),
\(N(v)=4/|P|\) and
\[
              (\operatorname{Tr} v)^2=4(1+2|P|)/P^2 .
\]
This is impossible since \(1+2|P|\equiv3\bmod4\).
Thus \(s^2-us-1=0\) has degree two over \(\Q(u)\).
This proves irreducibility and hence separability.

\paragraph{Checking the places.}
At the real place take \(s=0\). At odd primes
\(\ell\nmid pd\) also take \(s=0\). Then \(P\) has even
valuation and is locally represented integrally by the norm
\(U^2-dV^2\), by scaling a unit representation in the split
or unramified quadratic algebra.
At every prime \(\ell\mid p\) we have \(\ell\ge7\).
Choose a residue \(s\) with
\(s(1-s^2)(1+s^2)\ne0\). The right side is a unit, again
giving an integral solution. In the second type, at \(d\)
we have \(P\equiv p\bmod d\) and the quartic has good
reduction. On the smooth completion of
\(v^2=R_P(s)\) over \(\mathbb F_d\) the genus-one bound \cite[Chapter~V]{AEC}
gives at least \(d+1-2\sqrt d\) points. Discard at most
two at infinity, four with \(v=0\), and four above
\(1+s^2=0\). A remaining point lifts, taking \(U\)
to be the square root and \(V=0\).

At two for the second type, \(P\equiv1\bmod8\), so take
\(s=0,\ V=0\). For the first type, \(P\equiv5\bmod8\),
take \(s=2,\ V=0\). Then \(R_P(2)=25P-12\equiv1\bmod8\).
In each case \(U\) exists in \(\Z_2\).
The images of all the finite local points are integral
and smooth in reduction. At two use \(2Z+1\), and at
\(s=0\) use \(Z=0\). At primes dividing \(p\) and at an odd \(d\),
if \(2Z+1\) vanishes then \(A_j\ne0\), and at least
one of \(4A_jX,-4dA_jY\) is nonzero by the constructed
unit representation, with \(X\) a unit at \(d\).

The Hasse principle and weak approximation for a Ch\^atelet
surface with an irreducible quartic on the right are the
unconditional theorem of Colliot-Th\'el\`ene, Sansuc and
Swinnerton-Dyer~\cite[Theorem B]{CTSSD143},
also stated in~\cite[p.~20]{Skor143}. Apply it to a smooth
projective model of \eqref{eq:chatelet143}. For any finite
set of primes, impose small open neighbourhoods of the
constructed points within the displayed affine open.
The desired integrality and smooth reduction of their
images persist there. We can additionally avoid any proper
closed subset by imposing a real open condition, since
the smooth real locus contains an open set of full
dimension. Dominance therefore gives Zariski dense
rational points satisfying all the specified conditions
on the section. In four variables the admissible integer
values of \(W\) are infinite, so these sections together
are dense in the full hypersurface.
\end{proof}

The last argument obtains rational points approximating
the indicated local data on the auxiliary surface.
It does not assert weak approximation for every prescribed
system of points on the target quartic or the existence
of a rational point integral at all primes at once.

\begin{corollary}\label{cor:oddextension143}
For an arbitrary number field \(E\) the second construction
works if \(X,Y\in EM\), \(W\) when present is integral there
and \(Z\in\{0,-1\}\).
One may also allow arbitrary totally real algebraic integers
\(Z\) provided \(A_j\) is totally real. These
upper bounds may also be taken in an algebraic extension
of \(EM\) all of whose finite subextensions have odd degree.
When that extension is totally real its entire ring of integers
is allowed in all coordinates.
\end{corollary}
\begin{proof}
For the assertion over \(EM\) with nonreal embeddings we
must also impose a real condition on the squared expression.
Specifically, when \(EM\) is not totally real we restrict
\(Z\) to \(\{0,-1\}\) or require that \(A_j\) be totally
real. Under either restriction we have \(A_j=0\).
The real condition holds automatically over totally real fields.
For a negative request take a finite subextension of odd
degree containing a proposed point. For a finite extension
of \(EM\), a primitive polynomial over \(EM\) remains
irreducible over any smaller field containing its coefficients.
Thus all the data descend, with the same odd degree, to
a finite layer containing \(E\). At a prime over \(p\)
on this layer the completion is \(\Q_p\). There is some
prime above it in the odd-degree extension with odd
ramification and residue degrees, by the degree formula.
At that prime \(d\) is a nonsquare unit, so the norm
on the left has even valuation whereas the right hand
side has odd valuation. The positive witnesses are unchanged.
\end{proof}

\begin{example}
Take \(p=61,d=2\) and \(W=0\) when present.
The identity \(69-2\cdot2^2=61\) gives an integral
point as soon as \(\sqrt{69}\) belongs to the field.
At \(s=2\) one has \(R_{61}(2)=1513\equiv1\bmod8\),
as required at two.

For a smaller calculation outside the chosen progression
take \(p=13,d=2\) and \(W=0\)
when present. A positive witness with \(t=2\) uses
\(\sqrt{21}\), since \(21-2\cdot 4=13\).
At the auxiliary parameter \(s=6\) one has
\[
 R_{13}(6)=13\cdot37^2-420=17377=147^2-2\cdot46^2.
\]
Thus \((X,Y,Z)=(147/37,46/37,-144/1369)\) is a rational
solution integral away from 37. This calculation illustrates
the two constructions separately, without imposing the growth
conditions on the illustrative radicand.
\end{example}

\begin{corollary}\label{cor:even143}
For every integer \(p\) in either progression in
Theorem~\ref{th:allrings143}, including negative and composite
parameters, the set of degrees of totally real number fields
over which \(F_j=0\) has an integral point is exactly
\(2\mathbb Z_{>0}\), for both \(j=3,4\). Infinitely many
linearly disjoint real quadratic fields give points with
all coordinates except \(X\) in \(\Z\).
\end{corollary}
\begin{proof}
In the first progression the Jacobi symbol
\((2/|p|)\) is \(-1\), since \(p\equiv5\bmod8\).
In the second, \((d/|p|)=(p/d)=-1\) by reciprocity
and \(p\equiv1\bmod4\). For \(p<0\) the reciprocity sign
at \(|p|\equiv3\bmod4\) cancels the sign from \((-1/d)\).
Thus some odd prime \(l\mid p\) has odd valuation and
\(d\) is a nonsquare unit there. In every odd-degree
number field there is a place over \(l\) with both
ramification and residue degrees odd. In a totally real
field the same argument with \(Z\) as before forces
\(A_j=0\), which is impossible by valuation at that place.

Conversely, choose \(r\equiv1\bmod 8|p|d\) prime and
unramified in the compositum of all fields chosen so far.
Then \(-p/d\) is a square modulo \(r\). Take an arbitrarily
large positive \(t\) with \(v_r(p+dt^2)=1\), by avoiding
one lift of a simple root. The field generated by
\(\sqrt{p+dt^2}\) is real quadratic and ramifies at \(r\),
so is disjoint from the previous compositum. Set \(Y=t\)
and \(Z=W=0\) when applicable. To realise degree \(2m\),
extend such a quadratic field by the real cyclic field of
degree \(m\) inside \(\Q(\zeta_s)\), for a prime
\(s\equiv1\bmod 2m\) unramified in the quadratic field.
Total ramification at \(s\) gives disjointness.
\end{proof}

For \(d=2\) the obstruction over \(\Z\) is particularly
short. The equation forces \(Z\in\{0,-1\}\), and then
\(X^2-2Y^2\equiv5\bmod8\), since the optional factor
\((1+2W)^2\) is one modulo eight. An odd value of
\(X^2-2Y^2\) is one or seven modulo eight. Thus every
ordinary integer instance in this whole progression has
the same negative answer, although every finite collection
of local tests admits simultaneous rational witnesses.

The dependence of \(d\) on the ground field has a concrete
reason. If \(\sqrt2\in E\) and \(p\equiv1\bmod4\), the pair
\[
          X=(p+1)/2,\qquad Y=\sqrt2\,(p-1)/4
\]
is integral and satisfies \(X^2-2Y^2=p\) identically.
Consequently \(d=2\) cannot work with the same labels
over all the larger rings.

\section[Prime degree in one coordinate]{Cyclic covers that detect one prime degree}
\label{sec:covers143}

There is a different construction in which one can read
the degrees of \emph{every} subfield. Here the polynomial
degree grows with the tested prime. For \(k\ge1\) put
\[
 h(u)=(u^2-13)(u^2-17)(u^2-221),\qquad
 z=p^2\left(h(x_1)^2+\sum_{j=2}^k x_j^2\right).
\]
The polynomial \(h\) has no rational root. At any odd
prime away from \(13,17\), at least one of \(13,17,221\)
is a unit square. At \(13\) use \(17\), at \(17\) use
\(13\equiv8^2\), and at two use \(17\equiv1\bmod8\).
Thus \(h\) has roots in every \(\Z_l\) and in \(\mathbb R\).

\begin{theorem}\label{th:cover143}
For every odd prime \(p\) and every \(k\ge1\) there is an
explicit geometrically irreducible polynomial \(F_{p,k}\)
in \(\Z[\mathbf x,Y]\), monic of degree \(p\) in \(Y\),
with these properties.
\begin{enumerate}
\item At every ordinary integer tuple \(\mathbf x\), the
specialisation is irreducible over \(\Q\) and generates
a totally real cyclic field of degree \(p\). Its ramified
primes are exactly
\[
       \{r:v_r(\Phi_{p^2}(z))\not\equiv0\bmod p\}.
\]
This set is nonempty and all its members are one modulo \(p^2\).
\item For any prescribed finite set of rational primes a
single integer tuple, with \(x_2=\cdots=x_k=0\), gives a
simple integral root locally at each of them. The resulting
field splits completely at all of them.
\item Given any finite set of allowed ramified primes, all
ordinary integer tuples giving fields unramified outside
this set can be effectively listed.
\end{enumerate}
\end{theorem}

\begin{proof}
Let \(\zeta\) be a primitive \(p\)-th root of unity and
take \(T\) initially transcendental. For \(1\le a,j<p\)
let \(e_{j,a}\) be the representative of \(j/a\bmod p\)
between 1 and \(p-1\). Put \(L_a=1-\zeta^aT\) and set
\[
 A_j=\prod_a L_a^{e_{j,a}},\quad W^p=A_1,\quad
 W_j=W^j\prod_a L_a^{-\lfloor je_{1,a}/p\rfloor}.
\]
These are elements of a degree \(p\) Kummer extension
of \(\Q(\zeta)(T)\) by the simple valuation at \(L_1\).
Then \(W_j^p=A_j\). The powers of \(W\) of degrees below
\(p\) form a basis. In particular the \(p\) elements
\[
     \eta_s=\sum_{j=1}^{p-1}\zeta^{sj}W_j\quad(0\le s<p)
\]
are distinct. The automorphism \(W\mapsto\zeta W\)
cycles them. For \(b\in\F_p^\times\), lift
\(\zeta\mapsto\zeta^b\) by \(W\mapsto W_b\).
It takes \(W_j\) to \(W_{bj}\), with the subscript reduced
modulo \(p\). Indeed both monomials have the same \(p\)-th
power and, on reducing exponents of \(W\) below \(p\),
both have coefficient one as monomials in \(W,L_a\).
These lifts form a subgroup commuting with the cycle
and fixing each \(\eta_s\).

Write \(G_p(T,V)=\prod_s(V-\eta_s)\).
It lies in \(\Z[T,V]\). To see this, average its expansion
over the cycle. Only products \(\prod W_j^{n_j}\) with
\(p\mid\sum jn_j\) remain. Each becomes
\(\prod_a L_a^{\sum_j n_j e_{j,a}/p}\), a polynomial with
algebraic integer coefficients. Invariance under all the
lifts gives the assertion. At \(T=0\) one may take \(W=1\),
giving \(G_p(0,V)=(V-(p-1))(V+1)^{p-1}\). Define
\[
          F_{p,k}(\mathbf x,Y)=p^{-p}G_p(z^p,pY+p-1).
\]
The constant part in \(T\) gives \(Y(Y+1)^{p-1}\), and
the other terms contain \(p^{2p}\) before division.
This proves integrality and monicity. Choosing \(h(x_1)=0\)
modulo the prescribed primes, and other coordinates zero,
makes zero a simple root modulo every one of them. For
\(l=p\) this uses the factor \(p^{2p}\) just noted.

For geometric irreducibility work over
\(\overline{\Q}(\mathbf x)\). The factors
\(1-\zeta^a z^p\) are pairwise coprime and squarefree.
Indeed their zeros have \(z\) nonreal, whereas every
critical value of \(z\) is real. Critical points have
\(x_j=0\) for \(j>1\) and \(h(x_1)h'(x_1)=0\), and the
six distinct real roots of \(h\) imply by Rolle's theorem
that every root of \(h'\) is real. Thus the radical still
has degree \(p\), and the distinct conjugates give
irreducibility. No global smoothness assertion is needed.
In fact \(h(x_1)=0,\ x_j=0\) for \(j>1,\ Y=-1\) gives
singular points over the algebraic closure.

Now take an ordinary integer tuple. Then \(z\ge p^2\).
For \(D=\Phi_p(z^p)=\Phi_{p^2}(z)\) we have
\[
  0<D-z^{p(p-1)}<2z^{p(p-2)}
                    <p z^{(p-1)^2}.
\]
The final term is at most the gap between the consecutive
\(p\)-th powers with bases \(z^{p-1}\) and \(z^{p-1}+1\).
Thus some prime \(r\) has valuation in \(D\) not divisible
by \(p\). Since \(p\nmid D\), every prime divisor \(r\)
of \(D\) gives order \(p^2\) for \(z\bmod r\) and hence
splits in \(\Q(\zeta)\). At a place over \(r\) exactly
one \(L_a\) vanishes in the residue field. Its valuation
is \(v_r(D)\), as their product is \(D\).
For the chosen \(r\) the radical therefore still generates
a degree \(p\) extension, totally ramified there. The same
basis and commuting lifts now show that every root of
the specialised equation generates the same cyclic degree
\(p\) field over \(\Q\). It is real by odd degree.
At primes away from \(p\) with valuations divisible by
\(p\), removing a local \(p\)-th power leaves a unit,
so the radical extension is unramified there by the
separable reduction of the unit equation. This includes
primes outside \(D\), since \(\Q(\zeta)\) is unramified
away from \(p\). At \(p\) the simple root already proved
gives complete splitting, as does every other prescribed
simple root, by Galois normality.

Finally, if ramification is restricted to a finite set
\(S_0\), write
\[
       \Phi_{p^2}(z)=b y^p,\qquad
       b=\prod_{r\in S_0} r^{e_r},\quad 0\le e_r<p.
\]
There are finitely many choices of \(b\). The cyclotomic
polynomial has distinct roots and degree \(p(p-1)\).
The effective superelliptic bound of B\'erczes, Evertse
and Gy\H{o}ry \cite[Theorem~2.1]{BEG} lists the possible
integer values of \(z\). Each gives a finite box for
\(\mathbf x\) by the positive sum and the growth of \(h\).
Checking the resulting finite list gives exactly the tuples.
\end{proof}

\begin{example}
For \(p=3\) one gets
\[
 G_3(T,V)=V^3-3(1+T+T^2)V-(2+T)(1+T+T^2).
\]
At \(x_1=0\) with all other coordinates zero, \(19\)
divides \(\Phi_9(z)\) exactly once. Analogous primes for
\(p=5,7\) are \(101,197\). The choice
\(x_1=354470595484358892331\) with the other coordinates
zero gives a simple root modulo all primes through 59 in
each of these three examples.
\end{example}

\begin{theorem}\label{th:cyclicmixed143}
Given a computable nondecreasing unbounded function
\(g\colon\mathbb N\to\Z_{\ge1}\), there is a computable
totally real procyclic field \(N/\Q\), all of whose finite
subfields have odd squarefree degree, with the following
property for every subfield \(J\subseteq N\).
For any odd prime \(p\), each \(k\ge1\), and any number
field \(F\) with \(p\nmid[F:\Q]\), the following are equivalent.
\begin{enumerate}
\item \(J\) contains a field of degree \(p\) over \(\Q\).
\item \(F_{p,k}\) has a zero in \(\Z^k\times\mathcal O_J\).
\item \(F_{p,k}\) has a zero in \(\Z^k\times FJ\).
\end{enumerate}
For each \(p,k\) there are only finitely many such points,
effectively listable given the degree \(p\) field when present.
Among the subfields of \(N\) are computable infinite fields
on which the set of affirmative primes has any prescribed
computably enumerable truth-table degree. The local degrees
of \(N\) are at most \(g(l)\) at \(l\), with computable
stabilisation. The composita of these computable fields
with any given number field have effective Northcott.
\end{theorem}
\begin{proof}
Partition the increasing list of odd primes effectively
into unconditional positions and positions indexed by
\((h,e,j)\in\mathbb N^3\), with an infinite unconditional
part and an effective inverse labelling. Mark a triple
if \(e\in W_h\), for a fixed uniform enumeration of
computably enumerable sets. Process newly marked positions
and unconditional ones by a fair schedule, one per step,
using each just once. Infinitely many unconditional positions
make each step computable. At step \(n\), let \(p\) be the
chosen prime and \(b_n\) the product of all degrees through
that step. Choose increasing thresholds \(H_n\ge n,p\),
above all earlier ramified primes, with
\[
    g(H_n)\ge b_n,\qquad H_n>(2n^2)^{(nb_n)^2}.
\]
Use Theorem~\ref{th:cover143} to choose an integer \(x_1\)
giving complete splitting through \(H_n\). Adjoin the field
of a root with other base coordinates zero. It works for
all \(k\). It is tamely ramified at some prime larger than
\(H_n\), and every ramified prime can be computed.

The distinct prime degrees give cyclic finite composita by
coprimality and a procyclic union \(N\). Every degree \(p\)
subfield is the unique chosen factor of that degree. If a
root belongs to \(FJ\) it generates a cyclic field \(K\)
of degree \(p\). Unless \(K\subseteq J\), one has
\([KJ:J]=p\), impossible since
\([FJ:J]=[F:F\cap J]\) divides \([F:\Q]\) by normality
of \(J/\Q\). Conversely the chosen factor supplies an
integral root. The finite list assertion follows by taking
the ramified primes of this unique factor and testing the
candidates in that field.

Retaining just the unconditional positions and the positions
with first index \(h\) gives the claimed truth-table degree.
One query to \(W_h\) suffices, and conversely \((h,e,0)\)
tests \(e\in W_h\). The free third index allows avoidance
of any finite list of primes. All steps after the first
threshold covering \(l\), including that step, split at
\(l\). The previous degree is at most \(g(l)\).
At large steps \(n\ge [F:\Q],|\operatorname{disc}F|\)
the chosen ramified prime is unramified in the preceding
compositum with \(F\). Inertia is the whole new cyclic
group. The height argument in the proof of
Theorem~\ref{th:mixed143} applies verbatim with degree at
most \(nb_n\) and a nonidentity conjugation. This proves
the effectivity and membership assertions.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}